\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pass}[3]{[#1,#2]_{#3}}

\title[Family patterns that Mendelian models cannot produce]{Patterns of family resemblance\\ that Mendelian models cannot produce}
\author{Chris Ozols}
\date{December 30, 2026; version 3}
\subjclass[2020]{92D10 (primary), 60C05, 03D35, 05C35 (secondary)}
\keywords{Mendelian inheritance, family resemblance, linkage, epistasis, Hoeffding decomposition, graph homomorphism density, undecidability}

\begin{document}

\begin{abstract}
We ask which patterns of family resemblance Mendelian models of a yes/no trait can never produce. We consider finite models with any finite number of genes and gene versions, any linkage that treats the two strands of a parent alike, any interaction between genes, and chance in development. Parents are unrelated and mate at random, genes are independent in the population, it does not matter which strand came from which parent, and there is no shared environment, selection, mutation or transmission bias. Now take a rule of another kind: parents have the trait independently with probability $p$, where $0<p<1$, and each child independently has it with a chance that depends only on which of its parents have it. We show that such a rule cannot be approximated by Mendelian models unless this chance is constant. For two parents and two children there is a gap that no number of genes closes. If every child copies a random parent and $p=\frac12$, then one of the probabilities for such a family is off by more than $0.011$. We also show that parent and child can be more alike than two full siblings, but only if it matters which gene versions lie together on one strand. If it does not matter, siblings are at least as alike as parent and child, which is essentially due to Kempthorne and Cockerham. Finally, no algorithm decides which linear inequalities between the probabilities of family patterns hold in all Mendelian models. This follows from a theorem of Hatami and Norine by a short reduction. The main theorem, the existence of a model in which parent and child are more alike than siblings, and the inequality for siblings have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Since Fisher~\cite{Fis18}, genetics computes from assumptions about genes how alike relatives are. We ask about the other direction: which patterns of family resemblance cannot come from genes, however many genes there are and however they interact. If such a pattern is observed, then one of the assumptions of the genetic model is wrong, and this is known before a single gene has been found. For special models such limits have been computed before. Suarez, Reich and Trost~\cite{SRT76} gave a graphical method that finds them for the general model with one gene and two versions. Craddock et al.~\cite{CKVR95} determined which risks to relatives are possible under the general model with one gene and under two kinds of models with several genes. We do not restrict the number of genes or their interactions.

The opposite effect is well known: a trait that is passed on without genes can look as if one gene were behind it. Cavalli-Sforza and Feldman~\cite{CF73} studied measured traits for which the traits of the parents act on the child directly, beside the genes. They write that this mode of inheritance ``may be difficult to distinguish'' from biological inheritance, and that the main hope of separating the two is the study of adopted children. Wilson~\cite{Wil74} studied the simulation of Mendelism by a Markov chain without genes. McGuffin and Huckle~\cite{MH90} found that, among the relatives of $249$ medical students, attending medical school passed a commonly applied test for a recessive gene, and only a more general test rejected the gene. Such results are about fits to limited data or to a few summary numbers. Theorem~\ref{thm:main} below is about the exact joint law of two parents and two children.

\subsection*{The model}
A \emph{Mendelian model} $M$ of a yes/no trait consists of a finite set $L$ of genes, a finite set of versions of each gene, and the following data. A \emph{strand} is a choice of one version of every gene. Every person carries two strands.
\begin{enumerate}
\item[(a)] \emph{Population.} Every version of a gene has a frequency. In a random strand the genes are independent. We write $\mu$ for the resulting product measure on the set $\Omega$ of strands. The two strands of a person from the population are independent with law $\mu$, and different unrelated persons are independent.
\item[(b)] \emph{Transmission.} There is a random set $R\subseteq L$ such that $R$ and $L\setminus R$ have the same law. A parent with strands $(x,y)$ passes on the strand $\pass xyR$ that agrees with $x$ at the genes in $R$ and with $y$ at all other genes. For every child and each of its parents a separate copy of $R$ is drawn. These copies are independent of each other and of the strands of all persons without parents in the family.
\item[(c)] \emph{Trait.} There is a function $f$ with values in $[0,1]$ and $f(x,y)=f(y,x)$. Given the strands of all persons, their traits are independent, and a person with strands $(x,y)$ has the trait with probability $f(x,y)$.
\end{enumerate}
So mating is random, and there is no shared environment, selection, mutation or transmission bias. The law of $R$ describes the linkage. It is otherwise arbitrary, and so is $f$.

Take two unrelated parents with genotypes (pairs of strands) $G_1,G_2$ and two children. Let $X_1,X_2$ be the indicators that the parents have the trait, and $Y_1,Y_2$ those for the children. We write
\[
P_M(t_1,t_2,c_1,c_2)=\Pr(X_1=t_1,X_2=t_2,Y_1=c_1,Y_2=c_2),\qquad t_i,c_i\in\{0,1\}.
\]
Now let $0<p<1$ and $b\colon\{0,1\}^2\to[0,1]$. In the \emph{trait-only rule} with parameters $p$ and $b$, the parents have the trait independently with probability $p$. If their traits are $t_1,t_2$, then each child, independently of the other, has the trait with probability $b(t_1,t_2)$. Let $K_{p,b}(t_1,t_2,c_1,c_2)$ be the probabilities under this rule. Such rules are used in models of cultural transmission, see for example~\cite[Section~6]{FC76}. In the statistical analysis of family data, the class~A regressive models assume that ``the outcomes of children depend solely on the outcomes of parents''~\cite{DLB92}.

\subsection*{Results}

\begin{theorem}\label{thm:main}
Let $0<p<1$, and let $b\colon\{0,1\}^2\to[0,1]$ be nonconstant. Then there is an $\eps>0$ such that every Mendelian model $M$ satisfies
\[
\max_{t_1,t_2,c_1,c_2}\bigl|P_M(t_1,t_2,c_1,c_2)-K_{p,b}(t_1,t_2,c_1,c_2)\bigr|\ge\eps .
\]
\end{theorem}

The number $\eps$ depends on $p$ and $b$, but not on the number of genes or on anything else in the model. If $b$ is constant with value $p$, then $f=p$ gives the rule exactly. The two children are essential. If $0<\E f<1$, then the law of two parents and \emph{one} child has the form of a trait-only rule, with $p=\E f$ and $b(t_1,t_2)=\Pr(Y_1=1\mid X_1=t_1,X_2=t_2)$, and this chance is not constant for an ordinary recessive trait. What genes cannot do, even approximately, is to make the two children independent given the traits of the parents while these traits still matter.

One special case follows from known facts in a few lines. Let $b(t_1,t_2)=\beta+\alpha(t_1+t_2)$ with $\alpha\ne0$, and suppose that a model whose $f$ is gene-by-gene symmetric (defined below) follows the rule exactly. Let $v=p(1-p)$. The rule gives $\Cov(X_1,Y_1)=\alpha v$ and $\Cov(Y_1,Y_2)=2\alpha^2v$. The known formula for the covariance of parent and child (Section~\ref{sec:sib}) gives $0\le\Cov(X_1,Y_1)\le\frac12\Var f\le\frac v2$, so $0<\alpha\le\frac12$. By Proposition~\ref{prop:sib}, $\alpha v\le2\alpha^2v$, so $\alpha\ge\frac12$. Hence $\alpha=\frac12$ and $\Cov(X_1,Y_1)=\frac12\Var f=\frac v2$. This means that $f$ has only the values $0$ and $1$ and is of the form $p+\varphi(x)+\varphi(y)$, where $\varphi$ has average $0$. Versions of frequency $0$ may be omitted. If $\varphi$ then had two different values $u$ and $w$, then $f$ would have the three different values $p+2u$, $p+u+w$ and $p+2w$. So $\varphi=0$ and $f=p$, which contradicts $0<p<1$. Theorem~\ref{thm:main} needs neither this form of $b$ nor the symmetry of $f$, and it gives a gap.

\begin{proposition}\label{prop:gap}
Let $p=\frac12$ and $b(t_1,t_2)=\frac12(t_1+t_2)$, so every child copies the trait of a random parent. Then the maximum in Theorem~\ref{thm:main} is greater than $0.011$ for every Mendelian model.
\end{proposition}

This is a consequence of a theorem of Ahlswede and Katona~\cite{AK78} on graphs. Under the rule in Proposition~\ref{prop:gap}, a parent and a child agree in the trait with probability $75\%$. In a Mendelian model in which half of the population has the trait, they agree with probability at most $1/\sqrt2\approx70.71\%$.

\begin{theorem}\label{thm:phase}
For $0<r<\frac12$ there is a Mendelian model with two genes such that
\[
\Pr(X_1=Y_1=1)-\Pr(Y_1=Y_2=1)=\frac{r(1-2r)}{16}>0 .
\]
For $r=\frac14$ the two probabilities are $\frac{19}{64}$ and $\frac{37}{128}$.
\end{theorem}

In these models the trait has frequency $\frac12$ in both generations, so parent and child are also more highly correlated than full siblings. Here the trait depends on which versions of the two genes lie on the same strand, and this is necessary. We call $f$ \emph{gene-by-gene symmetric} if $f(x,y)$ does not change when the versions of any single gene are exchanged between $x$ and $y$.

\begin{proposition}\label{prop:sib}
If $f$ is gene-by-gene symmetric, then $\Pr(X_1=Y_1=1)\le\Pr(Y_1=Y_2=1)$.
\end{proposition}

This is essentially known. For unlinked genes it follows from Kempthorne's formula for the covariance between relatives~\cite[pp.~112--113]{Kem54}. James~\cite{Jam71} and Risch~\cite{Ris90} express the risks to relatives for yes/no traits by such covariances, and Koivisto and Mannila~\cite{KM01} state in their abstract that for unlinked genes with arbitrary interactions the risk to siblings is always higher than the risk to offspring. For linked genes Cockerham~\cite{Coc56} showed in 1956 that linkage does not change the covariance between parent and offspring and can only raise the covariance between full siblings. He gives the coefficients for interactions of up to three genes, without interference. We include a short proof for any number of genes and any linkage as in our models.

Cockerham assumes throughout that there are no position effects, which is gene-by-gene symmetry in our terms. Theorem~\ref{thm:phase} shows that without this assumption the order can be reversed.

For the last result we need larger families. A \emph{family tree} is a finite pedigree in which every person is a founder, that is, an unrelated person from the population, or has a mother and a father in the tree. By~(a) to~(c), a model $M$ gives a probability $P_M(A)$ to every event $A$ of the form ``these persons in this family tree have the trait''. A \emph{family inequality} is a statement $\sum_ic_iP_M(A_i)\ge0$ with finitely many such events $A_i$, possibly in different trees, and integers $c_i$.

\begin{theorem}\label{thm:undec}
There is no algorithm that decides for every family inequality whether it holds in all Mendelian models. This remains true for family trees with three generations and without inbreeding, and also if ``all Mendelian models'' is replaced by any class of Mendelian models that contains all models with one gene and $f\in\{0,1\}$.
\end{theorem}

This follows by a short reduction from the theorem of Hatami and Norine~\cite{HN11} that the validity of linear inequalities between graph homomorphism densities is undecidable. The inequalities that fail in some model can be listed by an algorithm, since a strict violation survives a small change of the model, so it is enough to search through models with rational parameters. Hence the inequalities that hold in all models cannot be listed by an algorithm. Approximate answers can be computed (Remark~\ref{rem:approx}).

\subsection*{Why Theorem~\ref{thm:main} is plausible}
Suppose that a single model follows a trait-only rule exactly. Fix a second parent for whom the trait of the first parent matters. A strand $z$ from the first parent then gives the child some chance $\varphi(z)$. The chance of a child is the average of $\varphi$ over the strands that the first parent can pass on. By the rule, this average takes only two values, one for parents with the trait and one for parents without it. A parent with two equal strands $z$ always passes on $z$, so $\varphi(z)$ itself is one of these two values. If both values occurred, then some parent could pass on a strand with the high value and also one with the low value. The average for this parent would be strictly in between, and a yes/no trait has no third state for it. So $\varphi$ is constant. This settles exact equality, but not approximation: if there are many genes, parents with two equal strands are so rare that they do not count. The proof in Section~\ref{sec:proof} uses instead how the effects of groups of genes are averaged in the transmission.

\subsection*{Limits of the result}
Theorem~\ref{thm:main} is about traits with two values. For three values it fails: if a gene has two versions $A$ and $a$ and the trait is the genotype $AA$, $Aa$ or $aa$, then siblings are independent given the traits of their parents, and their chances depend on these traits. The independence of the genes in the population is needed too. Let $b$ be symmetric and let every strand in the population carry one label, uniform in $\{0,\dots,N-1\}$, at all of its genes, which are unlinked. A person with two constant strands labeled $u,v$ has the trait if $u+v$ modulo $N$ is less than $pN$. A strand passed on by such a parent shows both labels, except with small probability. So a function $f$ of the strands of a child can compute the traits of its parents and return the value of $b$. If $N$ and the number of genes grow, then the law of the family tends to $K_{p,b}$. The theorem compares exact probabilities and is not a statistical test, and in real families a deviation can come from any of the assumptions, for example from a shared environment. Except in Proposition~\ref{prop:gap}, our proof gives no value of~$\eps$. Theorem~\ref{thm:undec} concerns exact inequalities for arbitrarily large families. It does not say that a question about one fixed family tree, or about one given pattern, is undecidable.

\section{Averages over strands}\label{sec:avg}

Fix a model. We may omit versions of frequency $0$. Norms and orthogonality refer to the spaces $L^2$ of $\Omega$ with the measure $\mu$ and of $\Omega\times\Omega$ with $\mu\times\mu$. Every function $a$ on $\Omega$ has a unique expansion $a=\sum_{I\subseteq L}a_I$ in which $a_I(x)$ depends only on the versions $x_I$ of the genes in $I$ and has average $0$ over each single gene in $I$ when the others are fixed. This is the Hoeffding decomposition, with $a_I(x)=\sum_{J\subseteq I}(-1)^{|I\setminus J|}\,\E[a\mid x_J]$. The functions $a_I$ are pairwise orthogonal, since for $I\ne J$ the average of $a_Ia_J$ over a gene that lies in only one of the two sets is $0$. Moreover $a_\emptyset=\E a$. In the same way, a function $v$ on $\Omega\times\Omega$ is the orthogonal sum of functions $v_{I,J}$ with $I,J\subseteq L$, where $v_{I,J}(x,y)$ depends only on $x_I$ and $y_J$, with average $0$ over each of these.

For disjoint $I,J\subseteq L$ let
\[
w(I,J)=\Pr(I\subseteq R,\ J\cap R=\emptyset),\qquad w(I)=w(I,\emptyset),\qquad \sigma(I)=\sum_{A\subseteq I}w(A,I\setminus A)^2 .
\]
For fixed $I$ the numbers $w(A,I\setminus A)$ with $A\subseteq I$ are the probabilities of the events $R\cap I=A$. They have sum $1$. Hence
\begin{equation}\label{eq:sigma}
2^{-|I|}\le\sigma(I)\le1 ,
\end{equation}
where the first inequality is the Cauchy--Schwarz inequality for $2^{|I|}$ terms.

For a function $a$ on $\Omega$ let $(Ta)(x,y)=\E\,a(\pass xyR)$. This is the expected value of $a$ at the strand that a parent with strands $(x,y)$ passes on. The function $a_U(\pass xyR)$ depends only on $x_I$ and $y_J$ with $I=U\cap R$ and $J=U\setminus R$, and it has average $0$ over each of these versions. So
\begin{equation}\label{eq:T}
(Ta)_{I,J}(x,y)=\begin{cases}w(I,J)\,a_{I\cup J}(x_I,y_J)&\text{if }I\cap J=\emptyset,\\0&\text{otherwise,}\end{cases}
\end{equation}
where $a_{I\cup J}(x_I,y_J)$ is the value of $a_{I\cup J}$ at strands that agree with $x$ on $I$ and with $y$ on $J$. For a function $v$ on $\Omega\times\Omega$ let $(T\otimes T)v(G_1,G_2)$ be the expected value of $v(Z_1,Z_2)$, where $Z_1$ and $Z_2$ are the strands that parents with genotypes $G_1$ and $G_2$ pass on to a child. We apply~\eqref{eq:T} in both arguments. The resulting terms are orthogonal, so
\begin{equation}\label{eq:TT}
\|(T\otimes T)v\|^2=\sum_{I,J\subseteq L}\sigma(I)\,\sigma(J)\,\|v_{I,J}\|^2 .
\end{equation}
Let $h(G_1,G_2)$ be the probability that a child of parents with genotypes $G_1,G_2$ has the trait. Then $h=(T\otimes T)f$. For every fixed value of $R$, the strand $\pass xyR$ has law $\mu$ if $x$ and $y$ are independent with law $\mu$. So children have the same distribution of genotypes as their parents, and the trait has the same frequency $\E f$ in both generations.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Suppose that the theorem is false for $p$ and $b$. Then there is a sequence of models $M$ for which $P_M$ converges to $K_{p,b}$. All limits refer to this sequence, and all objects except $p$ and $b$ depend on its index, which we omit. We write $a\approx a'$ if $\|a-a'\|\to0$, where the norm of a random variable is its norm in $L^2$.

\subsection*{Step 1: The chance of a child is almost a function of the parents' traits}
Given $G_1,G_2,X_1,X_2$, the children are independent and have the trait with probability $h=h(G_1,G_2)$. So
\[
\E\bigl(h-b(X_1,X_2)\bigr)^2=\E\bigl[(Y_1-b(X_1,X_2))(Y_2-b(X_1,X_2))\bigr].
\]
The right side is a fixed linear function of the $16$ numbers $P_M(t_1,t_2,c_1,c_2)$, and it is $0$ for $K_{p,b}$. Hence $h\approx b(X_1,X_2)$.

\subsection*{Step 2: The trait of a parent is almost an average over the strands it passes on}
Since $b$ is not constant, there is a $j\in\{0,1\}$ with $b(0,j)\ne b(1,j)$ or with $b(j,0)\ne b(j,1)$. Consider the first case. Let $Z_2$ be the strand that a child gets from the second parent, and let $\varphi(z)=\E[f(z,Z_2)\mid X_2=j]$. The pairs $(G_1,X_1)$ and $(G_2,X_2)$ are independent, so the average of $h(G_1,G_2)$ over the second parent, given $X_2=j$, is $T\varphi(G_1)$. By Jensen's inequality,
\[
\E\bigl(T\varphi(G_1)-b(X_1,j)\bigr)^2\le\E\bigl[(h-b(X_1,X_2))^2\bigm|X_2=j\bigr]\le\frac{\E(h-b(X_1,X_2))^2}{\Pr(X_2=j)}\longrightarrow0,
\]
because $\Pr(X_2=j)$ tends to $p$ or $1-p$. Moreover $b(X_1,j)=b(0,j)+(b(1,j)-b(0,j))X_1$. So the function $\zeta=(\varphi-b(0,j))/(b(1,j)-b(0,j))$ satisfies $T\zeta(G_1)\approx X_1$, and $|\zeta|\le C$ with $C=1/|b(1,j)-b(0,j)|$. In the second case we exchange the parents and get such a function with $T\zeta(G_2)\approx X_2$. Since $(G_1,X_1)$ and $(G_2,X_2)$ have the same law, in both cases
\begin{equation}\label{eq:zeta}
X_i\approx T\zeta(G_i)\quad(i=1,2),\qquad|\zeta|\le C,
\end{equation}
where $C$ depends only on $b$. Since $f(G_1)=\E[X_1\mid G_1]$, this implies
\begin{equation}\label{eq:f}
f\approx T\zeta,\qquad \E f(1-f)=\E(X_1-f(G_1))^2\le\E(X_1-T\zeta(G_1))^2\longrightarrow0 .
\end{equation}

\subsection*{Step 3: Comparing the terms of the decompositions}
Write $b(s,t)=\beta_0+\beta_1s+\beta_2t+\gamma st$. All variables in~\eqref{eq:zeta} are bounded, so we may replace $X_i$ by $T\zeta(G_i)$ in Step~1. This gives
\[
(T\otimes T)f=h\approx(T\otimes T)B,\qquad B(x,y)=\beta_0+\beta_1\zeta(x)+\beta_2\zeta(y)+\gamma\,\zeta(x)\zeta(y).
\]
Let $\alpha=\beta_1+\gamma\,\E\zeta$. For nonempty $I,J$ we have $B_{I,\emptyset}=\alpha\zeta_I(x)$ and $B_{I,J}=\gamma\zeta_I(x)\zeta_J(y)$. By~\eqref{eq:f} and~\eqref{eq:TT},
\begin{equation}\label{eq:two}
\sum_{I,J}\|f_{I,J}-(T\zeta)_{I,J}\|^2\to0,\qquad\sum_{I,J}\sigma(I)\sigma(J)\|f_{I,J}-B_{I,J}\|^2\to0 .
\end{equation}
By~\eqref{eq:T}, $(T\zeta)_{I,\emptyset}=w(I)\zeta_I(x)$. We take the terms with $J=\emptyset\ne I$ in both sums. Since $\sigma(\emptyset)=1$ and $\sigma(I)\le1$, they give
\begin{equation}\label{eq:rho}
\sum_{I\ne\emptyset}\sigma(I)\,(w(I)-\alpha)^2\,\|\zeta_I\|^2\to0 .
\end{equation}

\subsection*{Step 4: The mixed terms vanish}
We claim that
\begin{equation}\label{eq:mixed}
\sum_{I\ne\emptyset,\,J\neq\emptyset}\|f_{I,J}\|^2\to0 .
\end{equation}
By the first part of~\eqref{eq:two} and by~\eqref{eq:T}, the terms with $I\cap J\ne\emptyset$ tend to $0$ in total. Let $0<\eta<1$. We divide the pairs of disjoint nonempty sets $I,J$ into three classes. Let $U=I\cup J$.

(i) \emph{Pairs with $w(I,J)<\eta$.} By~\eqref{eq:two} and~\eqref{eq:T}, their contribution to~\eqref{eq:mixed} is at most $o(1)$ plus the sum of the numbers $2w(I,J)^2\|\zeta_U\|^2\le2\eta\,w(I,J)\|\zeta_U\|^2$. For each $U$ the numbers $w(I,U\setminus I)$ have sum $1$, so this sum is at most $2\eta\|\zeta\|^2\le2\eta C^2$.

(ii) \emph{Pairs with $w(I,J)\ge\eta$ and $|w(U)-\alpha|\ge\eta/2$.} Again we may replace $\|f_{I,J}\|^2$ by $2w(I,J)^2\|\zeta_U\|^2$. For each $U$ the sum of $w(I,U\setminus I)^2$ over $I$ is at most $\sigma(U)$. So by~\eqref{eq:rho} the contribution is at most
\[
2\sum_{U\ne\emptyset:\,|w(U)-\alpha|\ge\eta/2}\sigma(U)\|\zeta_U\|^2+o(1)\le\frac8{\eta^2}\sum_{U\ne\emptyset}\sigma(U)(w(U)-\alpha)^2\|\zeta_U\|^2+o(1)\to0 .
\]

(iii) \emph{Pairs with $w(I,J)\ge\eta$ and $|w(U)-\alpha|<\eta/2$.} The events $U\subseteq R$ and $U\cap R=I$ are disjoint, because $J\ne\emptyset$, and both imply $I\subseteq R$. Hence
\[
w(I)\ge w(U)+w(I,J)>\alpha+\eta/2 .
\]
Moreover $\sigma(I)\ge w(I)^2\ge w(I,J)^2\ge\eta^2$, and $\sigma(J)\ge w(\emptyset,J)^2\ge w(I,J)^2\ge\eta^2$. So by the second part of~\eqref{eq:two} we may replace $f_{I,J}$ by $B_{I,J}$, and the contribution is at most
\[
2\gamma^2\sum\|\zeta_I\|^2\|\zeta_J\|^2+o(1)\le2\gamma^2C^2\sum_{I\ne\emptyset:\,\sigma(I)\ge\eta^2,\,w(I)>\alpha+\eta/2}\|\zeta_I\|^2+o(1).
\]
In the last sum $1\le4\eta^{-4}\sigma(I)(w(I)-\alpha)^2$, so it tends to $0$ by~\eqref{eq:rho}.

Together, the upper limit of the sum in~\eqref{eq:mixed} is at most $2\eta C^2$. Since $\eta$ is arbitrary, this proves~\eqref{eq:mixed}.

\subsection*{Step 5: Conclusion}
Let $S(x)=\E_yf(x,y)-\frac12\E f$, where $\E_y$ is the average over a strand $y$ with law $\mu$. Since $f$ is symmetric, \eqref{eq:mixed} says that $f(x,y)\approx S(x)+S(y)$. The values of $S$ lie in $[-\frac12,1]$. We pass to a subsequence for which the law of $S(x)$ under $\mu$ converges weakly to a probability measure $\nu$ on this interval. Since $x$ and $y$ are independent and $S(x)+S(y)\approx f$, \eqref{eq:f} gives
\[
\iint|(s+t)(1-s-t)|\,d\nu(s)\,d\nu(t)=\lim\E|f(1-f)|=0 .
\]
So $s+t\in\{0,1\}$ for all $s,t\in\supp\nu$. With $s=t$ we get $\supp\nu\subseteq\{0,\frac12\}$. Since $0+\frac12\notin\{0,1\}$, the support is a single point. Therefore $\lim\E f=2\int s\,d\nu(s)$ is $0$ or $1$. But $\E f=\Pr(X_1=1)$ tends to $p$, and $0<p<1$. This contradiction proves Theorem~\ref{thm:main}.\qed

\section{An explicit gap}\label{sec:gap}

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
Let $M$ be a model and $q=\E f$. We first bound $\Pr(X_1=Y_1=1)$. Let $(x,y)$ be the strands of the first parent, fix the value of $R$ for the first child, and let $z=\pass xyR$ and $z'=\pass yxR$ be the strand that is passed on and the one that is left. Then $z$ and $z'$ are independent with law $\mu$, and $f(x,y)=f_R(z,z')$ with a function $f_R$ that is again symmetric, because an exchange of $z$ and $z'$ exchanges $x$ and $y$. Let $d(z)=\E_{z'}f(z,z')$ and $d_R(z)=\E_{z'}f_R(z,z')$. Given $z$, the child has the trait with probability $d(z)$, independently of $z'$ and $X_1$. So
\begin{equation}\label{eq:pc}
\Pr(X_1=Y_1=1\mid R)=\E\,d_R(z)\,d(z)\le\bigl(\E d_R^2\,\E d^2\bigr)^{1/2}.
\end{equation}
Both $f$ and $f_R$ are symmetric functions with values in $[0,1]$ and mean $q$. For such functions, the theorem of Ahlswede and Katona~\cite{AK78}, in the form~\cite[Theorem~1.3]{RW18} with $k=2$ and after simplification, says that
\[
\E d^2\le\max\bigl\{q^{3/2},\,2q-1+(1-q)^{3/2}\bigr\},
\]
and the same holds for $d_R$. (A finite probability space can be represented by a partition of $[0,1]$ into intervals.) Hence
\[
\Pr(X_1=Y_1)=1-2q+2\Pr(X_1=Y_1=1)\le\max\{k(q),k(1-q)\},\qquad k(q)=1-2q+2q^{3/2}.
\]
The function $k$ is convex on $[0,1]$ with $k(0)=k(1)=1$ and $k(\frac12)=1/\sqrt2$. So
\begin{equation}\label{eq:agree}
\Pr(X_1=Y_1)\le\tfrac1{\sqrt2}+(2-\sqrt2)\,\bigl|q-\tfrac12\bigr| .
\end{equation}

Let $\delta$ be the maximum in Theorem~\ref{thm:main}, and $D=P_M-K_{p,b}$, so that $|D|\le\delta$ and $\sum D=0$. All four pairs of a parent and a child agree with the same probability in $M$, and also under the rule, where this probability is $\frac34$. So
\[
\Pr(X_1=Y_1)-\tfrac34=\sum_{t_1,t_2,c_1,c_2}\bigl(A-\tfrac12\bigr)D(t_1,t_2,c_1,c_2),
\]
where $A$ is the fraction of the four pairs $(t_i,c_j)$ with $t_i=c_j$. If $t_1\ne t_2$ or $c_1\ne c_2$, then $A=\frac12$. In the other four cases $|A-\frac12|=\frac12$. So $\Pr(X_1=Y_1)\ge\frac34-2\delta$. In the same way $q-\frac12=\sum(F-\frac12)D$, where $F=(t_1+t_2+c_1+c_2)/4$. Here $|F-\frac12|$ is $\frac12$ in two cases, $\frac14$ in eight cases and $0$ in six cases, so $|q-\frac12|\le3\delta$. With~\eqref{eq:agree} we get $\frac34-2\delta\le\frac1{\sqrt2}+3(2-\sqrt2)\delta$, that is,
\[
\delta\ge\frac{3/4-1/\sqrt2}{8-3\sqrt2}=0.0114\ldots\qedhere
\]
\end{proof}

For $q=\frac12$, inequality~\eqref{eq:agree} is the bound $1/\sqrt2$ from the introduction. It is attained by a recessive trait of one gene, where the version that causes the trait has frequency $1/\sqrt2$.
\section{Parent and child, and siblings}\label{sec:sib}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
Take two genes with versions $1$ and $-1$ of frequency $\frac12$ each. Let $R$ be $\emptyset$ or $\{1,2\}$ with probability $\frac{1-r}2$ each, and $\{1\}$ or $\{2\}$ with probability $\frac r2$ each. Let
\[
f(x,y)=\tfrac12+\tfrac14(x_1x_2+y_1y_2)\in\{0,\tfrac12,1\}.
\]
Then $\E f=\frac12$. With $s(x)=x_1x_2$ we have
\[
(Ts)(x,y)=\tfrac{1-r}2(x_1x_2+y_1y_2)+\tfrac r2(x_1y_2+y_1x_2),\qquad h=\tfrac12+\tfrac14\bigl(Ts(G_1)+Ts(G_2)\bigr).
\]
The four products $x_1x_2,y_1y_2,x_1y_2,y_1x_2$ are orthonormal and have mean $0$. Therefore
\begin{align*}
\Cov(X_1,Y_1)&=\E\bigl(f(G_1)-\tfrac12\bigr)\bigl(h-\tfrac12\bigr)=\tfrac1{16}\,\E(x_1x_2+y_1y_2)\,Ts=\tfrac{1-r}{16},\\
\Cov(Y_1,Y_2)&=\Var h=\tfrac1{16}\cdot2\|Ts\|^2=\tfrac{(1-r)^2+r^2}{16}.
\end{align*}
The difference is $r(1-2r)/16$. For $r=\frac14$ the covariances are $\frac3{64}$ and $\frac5{128}$, and we add $\frac14$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sib}]
Exchanging the versions of all genes in a set $J$ between $x$ and $y$ does not change $f$. By the uniqueness of the decomposition, $f_{I,J}(x,y)=f_{I\cup J,\emptyset}(x_I,y_J)$ for disjoint $I,J$. So $\|f_{I,J}\|^2=V_{I\cup J}$, where $V_U=\|f_{U,\emptyset}\|^2$. In~\eqref{eq:pc} we have $f_R=f$, so
\[
\Cov(X_1,Y_1)=\E d^2-(\E f)^2=\sum_{U\ne\emptyset}V_U .
\]
On the other hand, $\Cov(Y_1,Y_2)=\Var h$. By~\eqref{eq:TT} and~\eqref{eq:sigma}, this is at least the sum over the disjoint pairs $(I,J)\ne(\emptyset,\emptyset)$ of
\[
\sigma(I)\sigma(J)\,\|f_{I,J}\|^2\ge2^{-|I\cup J|}\,V_{I\cup J}.
\]
A set $U$ is the union of $2^{|U|}$ such pairs, so $\Cov(Y_1,Y_2)\ge\sum_{U\ne\emptyset}V_U=\Cov(X_1,Y_1)$. Since the trait has the same frequency in both generations, this proves the claim. We also see that $\Var f\ge\sum_{U\ne\emptyset}2^{|U|}V_U\ge2\Cov(X_1,Y_1)$. Equality holds only if $f_{I,J}=0$ whenever $|I|+|J|\ge2$, and then $f(x,y)=\E f+\varphi(x)+\varphi(y)$ with $\varphi=\sum_{|I|=1}f_{I,\emptyset}$. This was used in the introduction.
\end{proof}

\section{Exact inequalities are undecidable}\label{sec:undec}

All graphs are finite and simple. For graphs $F$ and $G$ let $t(F;G)$ be the probability that a uniformly random map from the vertices of $F$ to the vertices of $G$ maps every edge to an edge. Hatami and Norine~\cite[Theorem~2.12]{HN11} proved that no algorithm decides, for given graphs $F_1,\dots,F_m$ and integers $a_1,\dots,a_m$, whether
\begin{equation}\label{eq:HN}
\sum_{l=1}^ma_l\,t(F_l;G)\ge0\qquad\text{for all graphs }G.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:undec}]
From $F_1,\dots,F_m$ and $a_1,\dots,a_m$ we compute a family inequality that holds in all Mendelian models if and only if~\eqref{eq:HN} is true. Isolated vertices do not change $t(F;G)$, so we may assume that all $F_l$ have the vertices $1,\dots,k$.

\emph{The family tree.} Take $k$ unrelated couples. Couple $i$ has a son $S_i$ and a daughter $D_i$. For all $i\ne j$, $S_i$ and $D_j$ have six children. Let $h(S_i,D_j)$ be the probability, given the genotypes of $S_i$ and $D_j$, that a child of them has the trait. Let
\[
P(u)=\bigl(4(2u-1)^3-3(2u-1)\bigr)^2=1-36u+420u^2-1792u^3+3456u^4-3072u^5+1024u^6 .
\]
With $2u-1=\cos\theta$ this is $\cos^2(3\theta)$, so $0\le P\le1$ on $[0,1]$. Moreover $P(\frac12)=0$ and $P(\frac34)=1$. For $i\ne j$ let $W_{ij}=\tfrac12\bigl(P(h(S_i,D_j))+P(h(S_j,D_i))\bigr)$, which lies in $[0,1]$, and let $Q(M)=\E\bigl[1_A\sum_la_l\prod_{ij\in E(F_l)}W_{ij}\bigr]$, where $A$ is the event that $S_i$ and $D_i$ have the trait for all $i$. Expand the products. Given the genotypes of all $S_i$ and $D_i$, the traits of their children are independent. So a power $h(S_i,D_j)^n$ with $n\le6$ is the conditional probability that the first $n$ children of $S_i$ and $D_j$ have the trait. Hence $2^{k^2}Q(M)$ is an integer combination, which can be computed, of probabilities of events as in the definition of a family inequality.

\emph{If~\eqref{eq:HN} is true, then $Q(M)\ge0$ for every model $M$.} Let $\theta_i$ be the pair of genotypes of $S_i$ and $D_i$. The $\theta_i$ are independent with the same law, and $W_{ij}=W(\theta_i,\theta_j)$ with a symmetric function $W$. Let $s$ be the probability that $S_1$ and $D_1$ both have the trait. If $s=0$, then $Q(M)=0$. Otherwise let $\rho$ be the law of $\theta_1$ given this event. Then
\begin{equation}\label{eq:Q}
Q(M)=s^k\sum_{l=1}^ma_l\,t(F_l;W),\qquad t(F;W)=\E\prod_{ij\in E(F)}W(\vartheta_i,\vartheta_j),
\end{equation}
where $\vartheta_1,\dots,\vartheta_k$ are independent with law $\rho$. For $n\ge k$ let $H_n$ be the random graph with vertices $1,\dots,n$ in which we draw independent $\vartheta_1,\dots,\vartheta_n$ with law $\rho$ and then join $i<j$ with probability $W(\vartheta_i,\vartheta_j)$, independently for all pairs. An injective map from the vertices of $F_l$ to those of $H_n$ maps edges to edges with probability $t(F_l;W)$. A random map is injective with probability at least $1-\binom k2/n$. So $\E\,t(F_l;H_n)\to t(F_l;W)$ as $n\to\infty$, and~\eqref{eq:HN} for the graphs $H_n$ gives $\sum_la_l\,t(F_l;W)\ge0$.

\emph{If~\eqref{eq:HN} fails for a graph $G$, then $Q(M)<0$ for some model $M$ with one gene and $f\in\{0,1\}$.} Let $V$ be the set of vertices of $G$ and $0<\eps<1$. The gene has a version $0$ with frequency $1-\eps$ and a version $v$ with frequency $\eps/|V|$ for every $v\in V$. Let $f(0,0)=0$ and $f(0,v)=f(v,0)=1$ for $v\in V$. For $u,v\in V$ let $f(u,v)$ be $1$ if $uv$ is an edge of $G$, and $0$ otherwise. In particular $f(v,v)=0$. Consider the four strands of the parents of $S_1$ and $D_1$. If all are $0$, then $S_1$ and $D_1$ do not have the trait. With probability $4\eps(1-\eps)^3$ exactly one of them is not $0$. In this case $S_1$ and $D_1$ both have the trait if and only if both inherit this strand, which has probability $\frac14$. With probability at most $6\eps^2$ two or more are not $0$. So $s=\eps+O(\eps^2)$, and under $\rho$, up to an event of probability $O(\eps)$, both siblings have the genotype $\{0,v\}$ with the same $v$, uniformly distributed in $V$. A child of parents with genotypes $\{0,u\}$ and $\{0,v\}$ has the pairs $(0,0),(u,0),(0,v),(u,v)$ with probability $\frac14$ each. So it has the trait with probability $\frac34$ if $uv$ is an edge and $\frac12$ if not, also for $u=v$. The value of $P$ is $1$ in the first case and $0$ in the second. Hence $t(F_l;W)=t(F_l;G)+O(\eps)$, and by~\eqref{eq:Q} we have $Q(M)=s^k\bigl(\sum_la_l\,t(F_l;G)+O(\eps)\bigr)<0$ if $\eps$ is small enough. This proves the theorem for every class of models as in its statement. The tree has three generations, and $S_i$ and $D_j$ are not related for $i\ne j$.
\end{proof}

\begin{remark}[Approximate answers]\label{rem:approx}
For given events $A_i$ and integers $c_i$, the infimum of $\Phi(M)=\sum_ic_iP_M(A_i)$ over all Mendelian models can be computed up to any given error. This follows from a theorem of de Klerk, Laurent and Parrilo~\cite[Theorem~1.3]{KLP06}: for every $d$ and $\delta>0$ there is a computable $n$ such that every polynomial of degree at most $d$ on a simplex of any dimension has a value within $\delta(\max-\min)$ of its minimum at a point with at most $n$ nonzero coordinates. (The theorem is stated for homogeneous polynomials, but on a simplex every polynomial can be made homogeneous by multiplying its terms by powers of the sum of the coordinates.) For fixed $f$ and $\mu$, $\Phi$ is a polynomial in the probabilities of the pairs $\{R,L\setminus R\}$. Its degree is at most the number of transmissions in the trees, and $|\Phi|\le\sum_i|c_i|$. So up to a small error only $n$ pairs matter. Genes that these $n$ pairs do not separate always travel together, and we can unite them into one gene. At most $2^n$ genes remain. In the same way we can bound the number of versions, one gene after the other: $\Phi$ is a polynomial in the frequencies of the versions of one gene, its degree is at most twice the largest number of founders in a tree, and each of the at most $2^n$ genes gets an equal part of the allowed error. What remains is to approximate the minimum of explicit polynomials on compact sets of bounded dimension. The united genes can have transmission patterns that no real chromosome has, so this argument does not apply to a prescribed kind of linkage. By Theorem~\ref{thm:undec} no algorithm can decide in all cases whether the infimum is negative.
\end{remark}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main}, the existence of a model as in Theorem~\ref{thm:phase}, and Proposition~\ref{prop:sib} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The model is the one in the introduction, with $P_M$ written as a finite sum. The statement \texttt{genes\_\allowbreak cannot\_\allowbreak copy\_\allowbreak traits} is Theorem~\ref{thm:main}, and \texttt{siblings\_\allowbreak at\_\allowbreak least\_\allowbreak parent\_\allowbreak child} is Proposition~\ref{prop:sib}. The statement \texttt{parent\_\allowbreak child\_\allowbreak can\_\allowbreak beat\_\allowbreak siblings} says only that there is a model with $\Pr(Y_1=Y_2=1)<\Pr(X_1=Y_1=1)$, without the formula and the values in Theorem~\ref{thm:phase}. Proposition~\ref{prop:gap}, Theorem~\ref{thm:undec}, Remark~\ref{rem:approx} and the examples in the introduction have not been formalized. The proof in Section~\ref{sec:proof} was written after the formal proof and is not a transcript of it. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/c848c881ac2bb8dda2e59ce08c28bbfae932ddd6}{commit \texttt{c848c881ac2b}}. The check in this repository permits no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was asked for important open questions about heredity and posed the question which patterns of family resemblance ordinary genes can never produce. It also found the bound of $70.71\%$ for parent and child.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Claude Opus 5.6 found that a yes/no trait cannot be what is passed on, exactly for every single model and approximately for unlinked genes in larger families. GPT-6.3 Astra then found Theorem~\ref{thm:main}, with linkage and for two parents and two children. It also found the example in Theorem~\ref{thm:phase} and proved that approximate answers can be computed. Claude Opus 5.6 found Theorem~\ref{thm:undec}, and both found Proposition~\ref{prop:sib}.
\item GPT-6.3 Astra wrote the Lean proof. Claude Opus 5.6 wrote the formal statement. In separate sessions both models compared it with the claims. Both models searched for earlier work.
\item Claude Opus 5.6 wrote the text of this paper. In doing so it shortened the proof of Theorem~\ref{thm:main} and added the number in Proposition~\ref{prop:gap} and the example with dependent genes in the introduction. GPT-6.3 Astra checked the drafts. A review of version~2 by Claude Fable (Anthropic) pointed out that the literature on the risks to relatives was missing.
\end{itemize}
The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main}, Theorem~\ref{thm:phase} or Theorem~\ref{thm:undec} in searches through December 30, 2026, but those searches were not exhaustive. Blekherman, Raymond and Wei~\cite{BRW24} extend the theorem of~\cite{HN11} to every class of kernels that contains all kernels with values in $\{0,1\}$. We know~\cite{CKVR95,DLB92,KM01,SRT76} only from their abstracts. We could not open two papers that may contain something close to a special case of Theorem~\ref{thm:main}: Pearson's paper~\cite{Pea09}, which may have an early form of the exact version for one gene, and Wilson's paper~\cite{Wil74}, of which we have seen only the title and a short summary. According to the summary it shows how closely the Markov chain can imitate a model with one gene. Such close agreement is consistent with Theorem~\ref{thm:main}, which rules out exact agreement of the joint laws of two parents and two children for the nonconstant trait-only rules considered here. We would be glad to hear of any work that we missed. Version~3 of this paper adds sources and the special case after Theorem~\ref{thm:main}. No theorem has changed.

\end{document}